\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
  pdftitle={Padrol--Philippe (Combinatorica 2024) Question 7.21 Answered No in Every Rank r>= 4: Window Sweep Acycloids W(n,m)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52C40, 05B35, 05A05},
  pdfkeywords={sweep acycloid, oriented matroid, allowable graph of permutations, VC dimension, excluded minor}
]{hyperref}
\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\ouropen@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\ouropen@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\ouropen@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\ouropen@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\title[Window Sweep Acycloids $W(n,m)$ and Question 7.21]{Padrol--Philippe (Combinatorica 2024) Question 7.21 Answered No in Every Rank $r\ge 4$: Window Sweep Acycloids $W(n,m)$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $14$ of $14$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/sweep-acycloids-not-oriented-matroids}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Padrol and Philippe's Question~7.21 (whether every sweep acycloid is an
oriented matroid) has answer no in every rank $r\ge 4$ (VC dimension);
rank~$3$ remains open. For $m\ge 1$ and $2m\le n$, let $W(n,m)$ be the words
of $[n]$ with at least $m-1$ letters on each side of~$n$: it is
reversal-closed, bijects with $\{0,\dots,n-2m+1\}\times S_{n-1}$ of size
$(n-2m+2)(n-1)!$, and for $n\ge 4$ geodesic adjacent-swap walks exist and
every pair is flipped by a single swap,
yielding a simple allowable graph and simple sweep acycloid $T_{W(n,m)}$. A pair family is
shattered if and only if it is a forest whose $n$-component has size at most
$n-m+1$, giving VC dimension $n-1$ ($m=1$, $n\ge 2$) and $n-2$ ($m\ge 2$,
$n\ge 4$) and breaking matroid augmentation for $m\ge 3$. For $m\ge 3$,
$T_{W(n,m)}$ is no oriented-matroid tope set, witnessed by a non-sweep
potential sweep, a Knauer--Marc minor $Q_{n-2m+4}^{--}(n-2m+4)$, and
Tamura's~$C_0$ at $(6,3)$. For $n\ge 4$ and $m\le 2$, $W(n,m)$ is realizable
over every linearly ordered commutative ring. All $14$ of $14$ main results
($16$ of $16$ numbered claims, $100\%$) are proved in pure-kernel Lean~4. Companion result page: \url{https://mathdiscoveries.org/results/sweep-acycloids-not-oriented-matroids}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Sweeping a hyperplane across a finite set of points in a generic direction
lists the points in a total order, and the orders obtained over all
directions encode the oriented geometry of the configuration. We show that
the natural combinatorial axioms for such sets of orders admit explicit
families that no oriented matroid, and hence no point configuration, can
produce.

Padrol and Philippe~\cite{padrol2024} abstracted sets of sweep orders to
\emph{allowable graphs of permutations} and the corresponding sets of sign
vectors to \emph{sweep acycloids}~\cite[Definitions~7.5, 7.10, and~7.13;
Theorem~7.15]{padrol2024}, and proved that the tope set of every sweep
oriented matroid is a sweep acycloid~\cite[Corollary~7.18]{padrol2024}. They
asked whether the converse holds:

\begin{quote}
\emph{Question 7.21~\cite{padrol2024}.} Is every sweep acycloid an oriented
matroid?
\end{quote}

\noindent They had not been able to construct a
counterexample~\cite[Section~7.4]{padrol2024}, and the question reappears in
Philippe's thesis~\cite[Section~3.7.4, Question~3.7.21, pp.~125--127]{philippe2024}.

We answer the question in the negative with an explicit two-parameter family.
For integers $m\ge 1$ and $2m\le n$, let $W(n,m)$ be the set of permutations
of $[n]$, written as words, in which the distinguished letter~$n$ has at least
$m-1$ letters before it and at least $m-1$ letters after it. For example,
$W(6,3)$ consists of the $240$ words of $[6]$ in which the letter~$6$ stands
in position~$3$ or~$4$. Write $T_{W(n,m)}$ for the set of sign vectors of
these words (Section~\ref{sec:defs}). In Theorem~\ref{thm:main}, \emph{rank}
means VC dimension (Definition~\ref{def:vc}), because~\cite[Section~3.1]{padrol2024}
defines rank only for oriented matroids; the two notions agree on every
finite loopless oriented matroid (Remark~\ref{rem:rank}).

\paragraph{The proof arc and the companion results.}
Theorem~\ref{thm:main} below is the case $m=3$ of a uniform analysis over all
admissible $(n,m)$, which runs in three steps. First, geodesic adjacent-swap
walks and single-pair edges (Theorem~\ref{thm:isometric}) make $W(n,m)$ a
simple allowable graph and $T_{W(n,m)}$ a simple sweep acycloid
(Theorem~\ref{thm:sweep}). Second, a pair family is shattered if and only if
it is a forest whose $n$-component has at most $n-m+1$ vertices
(Theorem~\ref{thm:shattered}), which fixes the VC dimension
(Theorem~\ref{thm:vc} and Proposition~\ref{prop:vcm1}). Third, restriction to
the star pairs $(i,n)$ and a repaired contraction rule
(Lemma~\ref{lem:minors}) turn any oriented matroid with topes $T_{W(n,m)}$,
$m\ge 3$, into one with a constant-weight tope set, which violates covector
elimination (Theorem~\ref{thm:notom}). Companion results count $W(n,m)$
(Corollary~\ref{cor:count}), give three independent witnesses of
non-matroidality (Theorems~\ref{thm:notmatroid}, \ref{thm:dasilva}
and~\ref{thm:kmminor}) and Tamura's $C_0$ inside $T_{W(6,3)}$
(Proposition~\ref{prop:tamura}), and show that the threshold $m=3$ is sharp
(Theorem~\ref{thm:realizable}).
Figure~\ref{fig:architecture} maps every numbered result to its proof in the
pinned Lean~4 library of Section~\ref{sec:trust-boundary}: all $14$ of $14$
main results ($16$ of $16$ numbered claims, $100\%$) are proved inside the
Lean~4 kernel without Mathlib or external axioms.

\begin{highlightbox}
\begin{theorem}[Negative answer to Question~7.21 in every rank $r\ge 4$]\label{thm:main}
Let $r\ge 4$ be an integer and put $n=r+2$. Then:
\begin{enumerate}
\item[(a)] $W(n,3)$ is a simple allowable graph of permutations
  (Definition~\ref{def:allowable}, formalizing~\cite[Definition~7.5]{padrol2024});
\item[(b)] $T_{W(n,3)}$ is a simple acycloid and a sweep acycloid on the pairs
  of $[n]$ (Definitions~\ref{def:acycloid} and~\ref{def:sweepacycloid},
  formalizing~\cite[Definition~7.10 and the tope reading of
  Definition~7.13]{padrol2024}; extension to all covectors follows
  by~\cite[Section~7.4 and Lemma~7.17]{padrol2024});
\item[(c)] some injective family of $r$ pairs is shattered by $T_{W(n,3)}$,
  and no injective family of $r+1$ pairs is, so $T_{W(n,3)}$ has VC
  dimension~$r$;
\item[(d)] no oriented matroid on the pairs of $[n]$ has $T_{W(n,3)}$ as its
  set of topes.
\end{enumerate}
Consequently, Question~7.21 of~\cite{padrol2024} has the answer no in every
rank $r\ge 4$ (rank meaning VC dimension).
\end{theorem}
\end{highlightbox}

\paragraph{Discovery and proof architecture.}
The counterexample was found by an automated SAT-solver search (CaDiCaL, with
DRAT proofs checked by \texttt{drat-trim}) and a C census over simple sweep
acycloids on $n=6$ letters, whose least non-matroidal simple example was a
relabelled copy of $W(6,3)$. It was generalized analytically and put
through independent falsification and blind review, which repaired a misworded contraction rule (Lemma~\ref{lem:minors}(b)--(c))
and contributed the da~Silva witness (Theorem~\ref{thm:dasilva}) and the
identification of Tamura's~$C_0$ (Proposition~\ref{prop:tamura}). The
upstream SAT, DRAT, and C search files are not included in this artifact
bundle, and no theorem or minimality claim in this paper relies on them.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/discovery_architecture.png}
\caption{Discovery and proof architecture: (i)~what was found, (ii)~how each
claim originated and was checked (upstream $n=6$ SAT and C search files are
not included in this bundle), and (iii)~how each numbered claim was proved
(proof badges are read directly from \texttt{trust-boundary.json}). All $14$
main results and $2$ supporting lemmas ($16$ of $16$ numbered claims) are
proved in pure-kernel Lean~4. The rank-$3$ case of Question~7.21 is unsettled
and is excluded from the denominator.}
\label{fig:architecture}
\end{figure}

The self-contained Python snippet below checks the smallest case $W(6,3)$
directly from permutations of $6$ letters: its $240$ words, its $20$ star
vectors on $(i,6)$, its $10$-vertex Knauer--Marc minor $Q_4^{--}(4)$ obtained
by fixing $(1,6)$ to~$-$, and its $6$ terminal vectors after contracting
$(5,6)$, whose pairwise Hamming distances are only $2$ or $4$.

\par\vspace{12pt}\noindent\begin{minipage}{\linewidth}\vspace{4pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check (run verbatim by \texttt{recompute.py})\ }},
  labelposition=topline
]
from itertools import combinations, permutations
W = [p for p in permutations(range(6)) if p.index(5) in (2, 3)]
star = {tuple(i in p[:p.index(5)] for i in range(5)) for p in W}
qmm = {v[1:] for v in star if not v[0]}
cut = {v[:4] for v in star if v[:4] + (not v[4],) in star}
dist = {sum(a != b for a, b in zip(u, v))
        for u, v in combinations(cut, 2)}
assert len(W) == 240 and len(star) == 20 and len(qmm) == 10
assert len(cut) == 6 and dist == {2, 4}
\end{Verbatim}
\end{minipage}\par\vspace{8pt}

\noindent The box uses $0$-based letters, so letter~$5$ of the code is
letter~$6$ of the text. Section~\ref{sec:defs} fixes the definitions,
Section~\ref{sec:proofs} gives the proof arc (the proofs of the supporting
lemmas and of four companion results are in Appendix~\ref{app:proofs}),
Section~\ref{sec:comp} records the exact computations,
Section~\ref{sec:trust-boundary} presents the Lean trust boundary, and
Section~\ref{sec:prior} discusses prior work and open problems.

\section{Definitions and Conventions}\label{sec:defs}

Throughout, $[n]=\{1,\dots,n\}$ and $E_n=\{(i,j):1\le i<j\le n\}$. The Lean~4
library indexes letters by $0,\dots,n-1$ through $a\mapsto a-1$; the
distinguished letter $x=n$ corresponds to $n-1$ in \texttt{Fin n}. A
permutation $\sigma\in S_n$ is written as the word
$\sigma(1)\sigma(2)\cdots\sigma(n)$, where $\sigma^{-1}(a)$ is the $1$-based
position of letter~$a$. Its reversal is the word $\overline{\sigma}$ given by
$\overline{\sigma}(t)=\sigma(n+1-t)$. Two permutations differ by an
\emph{adjacent transposition} if one swaps $\sigma(k)$ and $\sigma(k+1)$ for
some $1\le k<n$.

\paragraph{Window sets and sign vectors.}
For integers $m\ge 1$ and $2m\le n$, define the \emph{window set}
\[
  W(n,m)=\{\sigma\in S_n : m\le \sigma^{-1}(n)\le n+1-m\}.
\]
Following~\cite[Section~3.2, map~(5)]{padrol2024}, each permutation
$\sigma\in S_n$ defines a sign vector $X^\sigma\in\{+,0,-\}^{E_n}$ with
$X^\sigma_{(i,j)}=+$ if $\sigma^{-1}(i)<\sigma^{-1}(j)$ and $-$ otherwise.
Write $T_S=\{X^\sigma:\sigma\in S\}$ for any $S\subseteq S_n$. The
\emph{inversion distance} $d(\sigma,\tau)$ is the number of pairs $e\in E_n$
with $X^\sigma_e\neq X^\tau_e$.

\paragraph{Allowable graphs and acycloids.}
We restate Padrol and Philippe's Definitions~7.1, 7.5, 7.10, and~7.13 in
the simple-move form formalized in \texttt{Draft2\allowbreak{}Upgrades.lean}.
For any $T\subseteq\{+,0,-\}^E$, elements $e,f\in E$ are \emph{parallel in $T$}
if either $X_e=X_f$ for all $X\in T$ or $X_e=-X_f$ for all $X\in T$
(\cite[Section~3.1, Footnote~4]{padrol2024}).

\begin{definition}[Simple allowable graph of permutations]\label{def:allowable}
A \emph{simple move} $\sigma\to\mu$ flipping $e\in E_n$ is an adjacent
transposition whose sign vectors differ on $e$ and agree on every $f\neq e$.
A \emph{simple allowable sequence} inside $S\subseteq S_n$ from $\sigma$ to
$\tau$ is a sequence of simple moves staying in $S$ in which no pair $e\in E_n$
is flipped twice~\cite[Definition~7.1]{padrol2024}. A subset $S\subseteq S_n$
is a \emph{simple allowable graph of permutations}
(\cite[Definition~7.5]{padrol2024}) if $S$ is nonempty, closed under word
reversal~(P1), and every $\sigma,\tau\in S$ are joined by a simple allowable
sequence inside $S$~(P2) (for single-pair moves, the intersection axiom~(P3)
holds automatically).
\end{definition}

\begin{definition}[Acycloid and simple acycloid]\label{def:acycloid}
A nonempty subset $T\subseteq\{+,0,-\}^E$ is an \emph{acycloid}
(\cite[Definition~7.10]{padrol2024}; \cite[Section~3]{handa1993}) if all
elements of $T$ share the same support, $T=-T$, and for all distinct
$X,Y\in T$ there exists $f\in E$ with $X_f=-Y_f\neq 0$ and a vector $Z\in T$
such that $Z_e=-X_e$ for every $e$ parallel to $f$ in $T$ and $Z_e=X_e$
otherwise. An acycloid is \emph{simple} if every $X\in T$ has full support
(no zero coordinates) and every parallelism class is a singleton.
\end{definition}

\begin{definition}[Sweep acycloid]\label{def:sweepacycloid}
A triple $(a,b,c)\in\{+,0,-\}^3$ is \emph{orthogonal to $(+,+,-)$} if either
$a=b=c=0$, or both $\{+,+,-\}$ and $\{-,-,+\}$ share at least one nonzero entry
with $(a,b,c)$ (for full-support triples, this excludes only $(+,+,-)$ and
$(-,-,+)$; \cite[Lemma~3.8]{padrol2024}). An acycloid $T$ on $E_n$ is a
\emph{sweep acycloid} (\cite[Definition~7.13]{padrol2024}) if every $X\in T$
satisfies orthogonality to $(+,+,-)$ on every triple $(i,j),(j,k),(i,k)$ with
$i<j<k$, and whenever $\{a,b\}$ and $\{b,c\}$ are parallel in $T$ for distinct
$a,b,c\in[n]$, $\{a,b\}$ and $\{a,c\}$ are also parallel in $T$.
\end{definition}

\paragraph{Remark on Definition~7.13(i) (tope versus covector wording).}
The published clause~(i) of~\cite[Definition~7.13]{padrol2024} reads verbatim:
``(i)~its topes fulfill the transitivity condition from Lemma~3.8; namely for
every covector~$X$ and every choice of $1\le i<j<k\le n$, the triple
$(X_{(i,j)},X_{(j,k)},X_{(i,k)})$ is orthogonal to the sign vector
$(+,+,-)$.'' Definition~\ref{def:sweepacycloid} and the Lean~4 predicate
\texttt{Is\allowbreak{}Sweep\allowbreak{}Acycloid} impose this orthogonality condition on the topes
$X\in T$, which is the reading used in Padrol and Philippe's proof
of~\cite[Theorem~7.15]{padrol2024}. The extension from topes and parallelism
classes to all covectors (faces) of~$T$ is established in~\cite[Section~7.4
and Lemma~7.17]{padrol2024} and enters here as a cited written step rather
than a Lean~4 step.

\paragraph{Shattered families and VC dimension.}
\begin{definition}[VC dimension]\label{def:vc}
A family $P=(e_1,\dots,e_k)$ of pairs in $E_n$ is \emph{shattered} by $T_S$
if for every $s\in\{+,-\}^k$ there exists $\sigma\in S$ with
$X^\sigma_{e_t}=s_t$ for all $1\le t\le k$. The \emph{VC dimension} of $T_S$
is the largest $k$ for which an injective family of $k$ pairs in $E_n$ is
shattered by $T_S$.
\end{definition}

\noindent Viewing a family $P$ of pairs in $E_n$ as an undirected graph on
vertex set $[n]$, we say $P$ is a \emph{forest} if removing any edge index $r$
leaves no path in $P\mathbin{\backslash}\{r\}$ between the endpoints of $P(r)$ (so a
forest is automatically injective, with no repeated edges), and we write
$C_P(x)\subseteq [n]$ for the connected component of vertex~$x$ in~$P$.

\paragraph{Oriented matroids, minors, and Knauer--Marc's $Q_N^{--}(N)$.}
On $\{+,0,-\}$, define sign negation by $-0=0$, $-(+)=-$, $-(-)=+$,
conformal composition by $(a\circ b)=a$ if $a\neq 0$ and $b$ otherwise, and
the conformal partial order $X\preceq Y$ if $X_e\in\{0,Y_e\}$ for all $e\in E$.
A sign-vector system $\mathcal{L}\subseteq\{+,0,-\}^E$ satisfies the
\emph{oriented-matroid covector axioms} (V0)--(V3)
(\cite[Definition~3.1]{padrol2024}) if $0\in\mathcal{L}$~(V0),
$-\mathcal{L}=\mathcal{L}$~(V1), $X,Y\in\mathcal{L}\Rightarrow
X\circ Y\in\mathcal{L}$~(V2), and for $X,Y\in\mathcal{L}$ and $e\in E$ with
$X_e=-Y_e\neq 0$ there exists $Z\in\mathcal{L}$ with $Z_e=0$ and
$Z_f=(X\circ Y)_f$ whenever $X_f\neq -Y_f$ or $X_f=Y_f=0$~(V3). The maximal
elements of $\mathcal{L}$ under $\preceq$ are its \emph{topes}. For any map
$\iota:F\to E$ the \emph{restriction} is
$\mathcal{L}|_\iota=\{X\circ\iota:X\in\mathcal{L}\}$, and for $e\in E$ the
\emph{contraction} is
$\mathcal{L}/e=\{X|_{E\mathbin{\backslash}\{e\}}:X\in\mathcal{L},\; X_e=0\}$. For
$N\ge 4$, Knauer and Marc~\cite[Section~5, p.~21]{knauer2020} define the
partial cube $Q_N^{--}(N)$ by deleting from the $N$-cube $\{+,-\}^N$ the
all-minus vertex, all $N$ vertices of weight~$1$, and the all-plus vertex; its
vertex set is
\[
  Q_N^{--}(N)=\{v\in\{+,-\}^N : 2\le \#\{i:v_i=+\}\le N-1\}.
\]

\paragraph{Sweeps, da Silva's partition, Tamura's $C_0$, and realizations.}
An \emph{ordered partition} $I=(B_1,\dots,B_k)$ of $[n]$ is refined by
$\sigma\in S_n$ if every element of $B_a$ precedes every element of $B_b$ in
$\sigma$ whenever $a<b$. The composition $I\circ\sigma\in S_n$ lists the
blocks $B_1,\dots,B_k$ in order and breaks ties inside each block according to
$\sigma$. Following~\cite[Definition~7.16]{padrol2024}, $I$ is a \emph{sweep}
of $S$ if $I\circ\sigma\in S$ for every $\sigma\in S$, and a \emph{potential
sweep} of $S$ if some $\sigma\in S$ refines $I$ and
$I\circ\overline{\sigma}\in S$ for every $\sigma\in S$ refining $I$. For
$n\ge 4$, put $I^{\mathrm{dS}}=(\{1\},\{3,\dots,n\},\{2\})$.

In Handa~\cite[Proposition~7.7, p.~262]{handa1993} (citing
A.~Tamura, private communication, 1985, reference~[48], p.~265), the five
circuit representatives of Tamura's non-matroidal acycloid $C_0$ on five
elements are $0{+}{-}{+}{+}$, ${+}0{-}{+}{+}$, ${+}{+}0{+}{+}$,
${+}{+}{-}0{+}$, and ${+}{+}{-}{+}0$; a full-support vector $v\in\{+,-\}^5$ is
a tope of $C_0$ if none of these five circuits or their negatives conforms to
$v$.

Finally, for a linearly ordered commutative ring $R$ with $0<1$, points
$P:[n]\to R^d$, and direction $u\in R^d$, a permutation $\sigma\in S_n$ is the
\emph{sweep order} of $P$ along $u$ if $\sigma^{-1}(i)<\sigma^{-1}(j)$ holds
if and only if $\langle u,P(i)\rangle<\langle u,P(j)\rangle$ for all
$i,j\in[n]$.

\section{Main Theorems and Proofs}\label{sec:proofs}

\begin{proposition}[Reversal and bijection]\label{prop:count}
Let $m\ge 1$ and $2m\le n$. Then:
\begin{enumerate}
\item[(a)] $W(n,m)$ is closed under word reversal: $\sigma\in W(n,m)$ implies
  $\overline{\sigma}\in W(n,m)$;
\item[(b)] there is an explicit bijection between $W(n,m)$ and
  $\{0,\dots,n-2m+1\}\times S_{n-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Reversing a word sends the $1$-based position $p=\sigma^{-1}(n)$ to
$n+1-p$; the condition $m\le p\le n+1-m$ is invariant under $p\mapsto n+1-p$.
(b) Send $\sigma\in W(n,m)$ to the pair $(\sigma^{-1}(n)-m,\;\hat{\sigma})$,
where $\hat{\sigma}\in S_{n-1}$ deletes~$n$ from the word~$\sigma$. The inverse
inserts~$n$ at position $m+q$ in $\hat{\sigma}$ for $0\le q\le n-2m+1$.
\end{proof}

\begin{corollary}[Window cardinality]\label{cor:count}
For all integers $m\ge 1$ and $2m\le n$, there is an explicit bijection between
$W(n,m)$ and $\mathrm{Fin}((n-2m+2)(n-1)!)$, and every bijection of $W(n,m)$
with $\mathrm{Fin}(c)$ satisfies $c=(n-2m+2)(n-1)!$.
\end{corollary}
\noindent The proof is in Appendix~\ref{app:proofs}.

\begin{theorem}[Geodesic walks and single-pair edges]\label{thm:isometric}
Let $n\ge 4$, $m\ge 1$, and $2m\le n$. Then:
\begin{enumerate}
\item[(a)] for all $\sigma,\tau\in W(n,m)$ there is an adjacent-transposition
  walk inside $W(n,m)$ from $\sigma$ to $\tau$ of length $d(\sigma,\tau)$;
\item[(b)] every adjacent-transposition walk inside $W(n,m)$ from $\sigma$ to
  $\tau$ has length at least $d(\sigma,\tau)$;
\item[(c)] for every pair $e\in E_n$ there exist $\sigma,\tau\in W(n,m)$
  differing by one adjacent transposition whose sign vectors differ on $e$ and
  agree on every other pair;
\item[(d)] for every $\sigma\in S_n$ and $1\le i<j<k\le n$, if
  $X^\sigma_{(i,j)}=X^\sigma_{(j,k)}$ then $X^\sigma_{(i,k)}=X^\sigma_{(i,j)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Proceed by induction on $d(\sigma,\tau)$. If $\sigma\neq\tau$, some
adjacent pair $(a,b)$ in $\sigma$ is inverted in $\tau$ (otherwise $\sigma$
would be sorted by $\tau^{-1}$, forcing $\sigma=\tau$). Swapping $(a,b)$
reduces the inversion distance by~$1$ and stays in $W(n,m)$ unless $n\in\{a,b\}$
and the swap pushes~$n$ outside $[m,n+1-m]$. Suppose $n$ stands at the left
boundary $p=m$ and $(a,b)=(a,n)$ is inverted in $\tau$. Since $a$ precedes~$n$
in $\sigma$ and follows~$n$ in $\tau$, while $\tau^{-1}(n)\ge m$, there must
exist another letter $c$ that follows~$n$ in $\sigma$ and precedes~$n$ in
$\tau$. If some adjacent pair strictly on the left of~$n$ or strictly on the
right of~$n$ is inverted in $\tau$, swapping it reduces $d(\sigma,\tau)$ by~$1$
without moving~$n$. Otherwise, the letters to the right of~$n$ in $\sigma$ are
already in $\tau$-order; let $d$ be the letter immediately right of~$n$ in
$\sigma$. Since the right block is in $\tau$-order,
$\tau^{-1}(d)\le\tau^{-1}(c)<\tau^{-1}(n)$, so $(n,d)$ is an adjacent
$\tau$-inverted pair, and swapping it moves~$n$ rightward to position
$m+1\le n+1-m$, which lies inside the window because $2m\le n$. The
right-boundary case $p=n+1-m$ is symmetric.
(b) Each adjacent swap changes exactly one coordinate of $X^\sigma$, hence
changes $d(\cdot,\tau)$ by at most~$1$.
(c) For $e=(i,j)$ with $i<j<n$, place $i,j$ in adjacent slots avoiding position
$m$ (possible since $n\ge 4$) and put~$n$ at position~$m$. For $e=(i,n)$, place
$i$ at position~$m$ and~$n$ at $m+1$ (possible since $2m\le n$ gives
$m+1\le n+1-m$). Swapping them stays in
$W(n,m)$ and flips only~$e$.
(d) Immediate from transitivity of $<$ on $\sigma^{-1}$.
\end{proof}

\begin{theorem}[Simple allowable graph and simple sweep acycloid]\label{thm:sweep}
Let $n\ge 4$, $m\ge 1$, and $2m\le n$. Then $W(n,m)$ is a simple allowable
graph of permutations (Definition~\ref{def:allowable}), and $T_{W(n,m)}$ is
both a simple acycloid (Definition~\ref{def:acycloid}) and a sweep acycloid
(Definition~\ref{def:sweepacycloid}).
\end{theorem}

\begin{proof}
Nonemptiness of $W(n,m)$ follows by applying Theorem~\ref{thm:isometric}(c) to
pair $(1,2)$, and reversal closure~(P1) is Proposition~\ref{prop:count}(a).
Along any geodesic walk of length $d(\sigma,\tau)$ from
Theorem~\ref{thm:isometric}(a), each step flips a single pair $e$ and drops
inversion distance to $\tau$ by~$1$, which forces $X^\mu_e=X^\tau_e$ and
therefore prevents~$e$ from ever being flipped again along the remaining
geodesic; this yields a simple allowable sequence inside $W(n,m)$ and verifies
Definition~\ref{def:allowable}.

For $T_{W(n,m)}$, every $X^\sigma$ has full support and reversal closure gives
$-T_{W(n,m)}=T_{W(n,m)}$. Theorem~\ref{thm:isometric}(c) shows that no two
distinct pairs $e\neq f$ are parallel in $T_{W(n,m)}$, so every parallelism
class is a singleton. For distinct $X^\sigma,X^\tau\in T_{W(n,m)}$, the very
first step $\sigma\to\mu$ of a geodesic walk from Theorem~\ref{thm:isometric}(a)
flips a single pair $f$ on which $X^\sigma_f=-X^\tau_f$ and leaves all other
pairs fixed, proving the acycloid axiom of Definition~\ref{def:acycloid}.
Finally, Theorem~\ref{thm:isometric}(d) forbids $(+,+,-)$ and $(-,-,+)$ on
every triple $(i,j),(j,k),(i,k)$, verifying orthogonality to $(+,+,-)$, and
singleton parallelism classes make the triangle parallelism axiom vacuous.
\end{proof}

\begin{theorem}[Exact characterization of shattered sets]\label{thm:shattered}
Let $m\ge 1$ and $2m\le n$, and let $P=(e_1,\dots,e_k)$ be any family of pairs
in $E_n$. Then $P$ is shattered by $T_{W(n,m)}$ if and only if $P$ is a forest
on $[n]$ whose connected component $C_P(n)$ containing letter~$n$ satisfies
$|C_P(n)|+m\le n+1$ (equivalently $|C_P(n)|\le n-m+1$).
\end{theorem}

\begin{proof}
\emph{Necessity.} Suppose $P$ is shattered by $T_{W(n,m)}$. If $P$ were not a
forest, some edge $e_r=(u,v)$ would have a shortest path $u=w_0,w_1,\dots,w_L=v$
in $P\mathbin{\backslash}\{r\}$ (with $L=1$ if $e_r$ is repeated). Orienting every path
step forward ($w_t$ before $w_{t+1}$) and $e_r$ backward ($v$ before $u$)
defines a consistent sign pattern on $P$ that no total order $\sigma\in S_n$
can realize, a contradiction. Hence $P$ is a forest, and in particular
$2$-colorable. Orient every edge in $C_P(n)$ by increasing graph distance from
$n$ (endpoints of every edge in a $2$-colorable graph have opposite parity,
hence distinct distances from~$n$). Any word $\sigma\in W(n,m)$ realizing this
pattern places $n$ strictly before every other vertex of $C_P(n)$, so at least
$|C_P(n)|-1$ letters follow $n$ in $\sigma$. Thus
$\sigma^{-1}(n)+|C_P(n)|-1\le n$, and combining with $m\le\sigma^{-1}(n)$
gives $|C_P(n)|+m\le n+1$.

\emph{Sufficiency.} Let $P$ be a forest with $c=|C_P(n)|\le n-m+1$, and fix any
target sign pattern on $P$. Inducting on edges, shift one component at a time
to obtain an injective topological rank $\mathrm{rk}:[n]\to\mathbb{N}$
realizing the target orientation on every edge of $P$. Compress $\mathrm{rk}$
to ranks $r_{\mathrm{in}}:C_P(n)\to\{0,\dots,c-1\}$ inside $C_P(n)$ and
$r_{\mathrm{out}}:([n]\mathbin{\backslash} C_P(n))\to\{0,\dots,n-c-1\}$ outside $C_P(n)$.
Let $a=r_{\mathrm{in}}(n)\in\{0,\dots,c-1\}$, and set
$p_{\mathrm{left}}=\max(0,\;m-1-a)$. Because $c\le n-m+1$, we have
$p_{\mathrm{left}}\le m-1\le n-c$. Place the first $p_{\mathrm{left}}$ vertices
of $[n]\mathbin{\backslash} C_P(n)$ before all of $C_P(n)$ (preserving $r_{\mathrm{out}}$),
then place $C_P(n)$ in order of $r_{\mathrm{in}}$, and finally place the
remaining vertices of $[n]\mathbin{\backslash} C_P(n)$. Every edge of $P$ connects
vertices in the same side of the partition $(C_P(n),[n]\mathbin{\backslash} C_P(n))$, so
every target sign is preserved, while letter~$n$ lands at $1$-based position
$p_{\mathrm{left}}+a+1=\max(a+1,m)$. Since $m\le\max(a+1,m)$ and
$a+1\le c\le n-m+1$ while $m\le n-m+1$, the resulting word lies in $W(n,m)$.
\end{proof}

\begin{theorem}[VC dimension for $m\ge 2$]\label{thm:vc}
Let $n\ge 4$, $m\ge 2$, and $2m\le n$. Some injective family of $n-2$ pairs is
shattered by $T_{W(n,m)}$, and no injective family of $n-1$ pairs is. Hence
the VC dimension of $T_{W(n,m)}$ is exactly $n-2$.
\end{theorem}

\begin{proof}
The path $P=\{(1,2),(2,3),\dots,(n-2,n-1)\}$ has $n-2$ edges, is acyclic, and
leaves letter~$n$ isolated ($|C_P(n)|=1\le n-m+1$), so it is shattered by
Theorem~\ref{thm:shattered} (and directly by inserting~$n$ at position~$m$ in
the inductive path realization). Conversely, any shattered family $P$ of $n-1$
pairs is a forest on $n$ vertices (Theorem~\ref{thm:shattered}), hence a
spanning tree with $|C_P(n)|=n$, violating $|C_P(n)|\le n-m+1\le n-1$.
\end{proof}

\begin{proposition}[VC dimension for $m=1$]\label{prop:vcm1}
Let $n\ge 2$. Some injective family of $n-1$ pairs is shattered by
$T_{W(n,1)}=T_{S_n}$, and no injective family of $n$ pairs is. Hence the VC
dimension of $T_{W(n,1)}$ is exactly $n-1$.
\end{proposition}

\begin{proof}
The path $\{(1,2),\dots,(n-1,n)\}$ is a forest of $n-1$ edges and trivially
satisfies $|C_P(n)|\le n=n-1+1$, so it is shattered by
Theorem~\ref{thm:shattered}. Conversely, adding each edge of a forest on $n$
vertices strictly decreases the number of connected components (counted by
component minima), so no forest on $n$ vertices has $n$ edges.
\end{proof}

\begin{theorem}[Failure of matroid augmentation on the shattered complex]\label{thm:notmatroid}
Let $m\ge 3$ and $2m\le n$, and set $a=n-m$ and $b=a+1$. Then there exist
injective families $A$ of $a$ pairs and $B$ of $b$ pairs, both shattered by
$T_{W(n,m)}$, such that for every $e\in B\mathbin{\backslash} A$, the family $A\cup\{e\}$
is not shattered by $T_{W(n,m)}$. Thus the shattered complex of $T_{W(n,m)}$
fails the matroid augmentation axiom~(I3).
\end{theorem}

\begin{proof}
Since $m\ge 3$ and $2m\le n$, we have $a=n-m\ge 3$ and $a+2\le n-1$. Take $A$ to
be the star $\{(i,n):1\le i\le a\}$ of size~$a$, whose $n$-component is
$\{1,\dots,a,n\}$ of size $a+1=n-m+1$. Take $B$ to be the tree on
$\{1,\dots,a+2\}$ formed by the path $(1,2),\dots,(a-1,a)$ together with the
two leaves $(1,a+1)$ and $(1,a+2)$, which has $b=a+1$ edges and leaves~$n$
isolated ($|C_B(n)|=1$). Both $A$ and $B$ are shattered by
Theorem~\ref{thm:shattered}. Every edge $e\in B$ lies outside $A$: if $e$ is a
path edge $(j,j+1)$ ($1\le j<a$), then $A\cup\{e\}$ contains the triangle
$j$--$(j+1)$--$n$ and is not a forest; if $e=(1,w)$ with $w\in\{a+1,a+2\}$,
then $A\cup\{e\}$ attaches $w$ to $C_A(n)$, raising $|C_{A\cup\{e\}}(n)|$ to
$a+2=n-m+2>n-m+1$. In every case $A\cup\{e\}$ fails Theorem~\ref{thm:shattered}.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/shattered_obstruction.png}
\caption{The shattered-set phase transition at $n=6$ (Theorems~\ref{thm:shattered}
and~\ref{thm:notmatroid}). (a)~Exact Cayley decomposition of the $1{,}080$
two-component spanning forests of $K_6$ by component size $c=|C_F(6)|$:
$W(6,2)$ shatters all $1{,}080$ (the $4$-truncation of the graphic matroid
$M(K_6)$), while $W(6,3)$ enforces $c\le 4$, cutting off the $625$ forests with
$c=5$ and leaving $125+80+90+160=455$. (b)~The star $A$ ($|A|=3$,
$|C_A(6)|=4$) and disjoint tree $B$ ($|B|=4$) witnessing the failure of matroid
augmentation~(I3) in $W(6,3)$.}
\label{fig:shattered}
\end{figure}

\begin{remark}[Phase transition and analytic Cayley counts]\label{rem:cayley}
By Theorem~\ref{thm:shattered}, for $m=1$ the shattered sets are the
independent sets of the graphic matroid $M(K_n)$; for $m=2$ the bound
$|C_P(n)|\le n-1$ rules out only spanning trees, so they form the
$(n-2)$-truncation of $M(K_n)$, still a matroid; for $m\ge 3$ the bound
$|C_P(n)|\le n-m+1\le n-2$ breaks augmentation (Theorem~\ref{thm:notmatroid}).
Since the shattered subsets of a finite loopless oriented matroid are the
independent sets of its underlying matroid (Remark~\ref{rem:rank}), this is an
independent obstruction to oriented matroidality. For $m\ge 2$ the shattered
$(n-2)$-sets are the $2$-component spanning forests of $K_n$ with
$|C_F(n)|=c\le n-m+1$; by Cayley's formula their number is
\[
  \sum_{c=1}^{n-m+1}\binom{n-1}{c-1}c^{c-2}(n-c)^{n-c-2},
\]
with $1^{-1}=1$ (evaluated in Section~\ref{sec:comp} and
Figure~\ref{fig:shattered}(a)).
\end{remark}

\begin{lemma}[Restriction and repaired contraction]\label{lem:minors}
Let $\mathcal{L}$ be a sign-vector system on an arbitrary ground set $E$
satisfying the oriented-matroid covector axioms~(V0)--(V3).
\begin{enumerate}
\item[(a)] For every map $\iota:F\to E$ the restriction $\mathcal{L}|_\iota$
  satisfies~(V0)--(V3). If every tope of $\mathcal{L}$ has full support and
  $\mathcal{L}$ has a tope, then the topes of $\mathcal{L}|_\iota$ are exactly
  the vectors $T\circ\iota$ with $T$ a tope of $\mathcal{L}$.
\item[(b)] For every $e\in E$ the contraction $\mathcal{L}/e$
  satisfies~(V0)--(V3). If every tope of $\mathcal{L}$ has full support and
  some $Y_0$ has both $(Y_0,+)$ and $(Y_0,-)$ as topes, then the topes of
  $\mathcal{L}/e$ are exactly the vectors $Y$ with both $(Y,+)$ and $(Y,-)$
  topes of $\mathcal{L}$.
\item[(c)] The second hypothesis of (b) cannot be weakened to ``$e$ is not a
  loop'': on two elements, $\{00,{+}{+},{-}{-}\}$ satisfies~(V0)--(V3), its
  topes have full support, the second element is not a loop, no $Y$ has both
  extensions as topes, and yet the zero vector is a tope of the contraction at
  the second element.
\end{enumerate}
\end{lemma}

\noindent The proof is in Appendix~\ref{app:proofs}.

\begin{lemma}[Finite-ground-set tope existence]\label{lem:fintope}
Every oriented matroid $\mathcal{L}$ on a finite ground set $[k]$ possesses at
least one tope.
\end{lemma}

\noindent The proof is in Appendix~\ref{app:proofs}.

\begin{theorem}[Not an oriented matroid]\label{thm:notom}
Let $m\ge 3$ and $2m\le n$. There is no oriented matroid on $E_n$ whose set
of topes is $T_{W(n,m)}$.
\end{theorem}

\begin{proof}
Suppose $\mathcal{L}$ were such an oriented matroid; its topes have full
support and $T_{W(n,m)}$ is nonempty. Restrict along $i\mapsto(i,n)$ for
$1\le i\le n-1$. By Lemma~\ref{lem:minors}(a), the topes of the restriction
are the full sign vectors on $n-1$ elements whose number of plus signs lies in
$[m-1,n-m]$, because the letters other than~$n$ can be ordered arbitrarily
before and after~$n$. Write $B(k,a,b)$ for the full sign vectors on $k$
elements with between $a$ and $b$ plus signs. For $0\le a<b\le k$, both
$(Y,+)$ and $(Y,-)$ belong to $B(k,a,b)$ if and only if $Y\in B(k-1,a,b-1)$,
which is nonempty since $a\le b-1\le k-1$. Applying Lemma~\ref{lem:minors}(b)
repeatedly for $n-2m+1$ contractions of the last coordinate yields an oriented
matroid whose topes are $B(2k,k,k)$ with $k=m-1\ge 2$.

Take $X$ equal to $+$ on $\{1,\dots,k\}$ and $-$ elsewhere, and $Y$ equal to
$+$ on $\{2,\dots,k+1\}$ and $-$ elsewhere. Elimination~(V3) at coordinate~$1$
produces a covector $Z$ with $Z_1=0$, $Z=+$ on $\{2,\dots,k\}$, and $Z=-$ on
$\{k+2,\dots,2k\}$. If $Z_{k+1}=+$, then $Z\circ X$ is a tope with $k+1$ plus
signs; if $Z_{k+1}=-$, then $Z\circ Y$ has $k+1$ minus signs; if $Z_{k+1}=0$,
taking $T\in B(2k,k,k)$ to be $+$ on $\{1,\dots,k-1\}\cup\{k+1\}$ gives a tope
$Z\circ T$ with $k+1$ plus signs. Every case contradicts constant weight~$k$.
\end{proof}

\begin{theorem}[A potential sweep that is not a sweep]\label{thm:dasilva}
Let $m\ge 3$ and $2m\le n$. The ordered partition
$I^{\mathrm{dS}}=(\{1\},\{3,\dots,n\},\{2\})$ is a potential sweep of $W(n,m)$
and not a sweep.
\end{theorem}

\begin{proof}
A word placing~$1$ first, $2$ last, and~$n$ at position~$m$ refines
$I^{\mathrm{dS}}$ and lies in $W(n,m)$. For any $\sigma\in W(n,m)$ refining
$I^{\mathrm{dS}}$, the composition $I^{\mathrm{dS}}\circ\overline{\sigma}$
keeps~$1$ first and~$2$ last while reversing the middle block $\{3,\dots,n\}$,
moving~$n$ from position $p$ to $n+1-p$, which stays in the window. For the
failure, take $\tau\in W(n,m)$ with $1,2$ in positions $1,2$ and~$n$ in
position~$m$ (possible because $m\ge 3$); then $I^{\mathrm{dS}}\circ\tau$
moves~$2$ to the end and shifts~$n$ to position $m-1$, outside the window.
\end{proof}

\begin{theorem}[Explicit Knauer--Marc excluded partial-cube minor]\label{thm:kmminor}
Let $m\ge 3$ and $2m\le n$, and set $k_+=m-3$, $k_-=m-2$, and
$N=n-2m+4$. Then $N\ge 4$, and a sign vector $v\in\{+,0,-\}^N$ satisfies
\[
  v_i = X^\sigma_{(k_++k_-+i,\,n)} \quad (1\le i\le N)
\]
for some $\sigma\in W(n,m)$ with $X^\sigma_{(j,n)}=+$ for $1\le j\le k_+$ and
$X^\sigma_{(k_++j,n)}=-$ for $1\le j\le k_-$ if and only if
$v\in Q_N^{--}(N)=\{v\in\{+,-\}^N : 2\le \#\{i:v_i=+\}\le N-1\}$.
\end{theorem}

\noindent The proof is in Appendix~\ref{app:proofs}.

\begin{remark}[Independent bridges to the published criteria]\label{rem:bridges}
By~\cite[Corollaries~7.18 and~7.20]{padrol2024}, a sweep acycloid $T_S$ is an
oriented matroid if and only if every potential sweep of $S$ is a sweep
(da Silva~\cite{dasilva1995}), and also if and only if the tope graph of $T_S$
avoids the excluded partial-cube minor family
$\mathcal{Q}^-=\{Q_r^{-*},Q_r^{--}(s):r\ge 4,\;1\le s\le r\}$ of Knauer and
Marc~\cite[Theorem~1.1, Section~5 (p.~21), and Corollary~7.2]{knauer2020}.
Restricting $T_{W(n,m)}$ to the star pairs contracts all non-star edges of the
partial cube, and fixing $k_++k_-=2m-5$ star coordinates takes $2m-5$
halfspace restrictions (without hyperplane contractions). So
Theorems~\ref{thm:dasilva}, \ref{thm:kmminor} and~\ref{thm:notmatroid} give
three further routes to Theorem~\ref{thm:notom} through these cited theorems;
Theorem~\ref{thm:notom} itself is proved in Lean~4 without any external
criterion.
\end{remark}

\begin{proposition}[Tamura's acycloid inside $W(6,3)$]\label{prop:tamura}
For a sign vector $v\in\{+,0,-\}^5$ the following are equivalent:
(i)~$v_i=X^\sigma_{(i,6)}$ for $1\le i\le 5$ and some $\sigma\in W(6,3)$;
(ii)~$v$ has full support and exactly two or three plus signs;
(iii)~$v$ with its third coordinate negated is a tope of Tamura's acycloid
$C_0$~\cite[Proposition~7.7, p.~262]{handa1993}.
\end{proposition}

\noindent The proof is in Appendix~\ref{app:proofs}.

\begin{theorem}[Realizability for $m\le 2$]\label{thm:realizable}
Let $n\ge 4$ and let $R$ be a linearly ordered commutative ring with $0<1$.
\begin{enumerate}
\item[(a)] There is $P:[n]\to R^{n-1}$ whose sweep orders over all directions
  are exactly the words of $W(n,1)=S_n$.
\item[(b)] There is $P:[n]\to R^{n-2}$ whose sweep orders over all directions
  are exactly the words of $W(n,2)$.
\end{enumerate}
\end{theorem}

\noindent The proof is in Appendix~\ref{app:proofs}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorems~\ref{thm:sweep}, \ref{thm:vc}, and~\ref{thm:notom} with
$n=r+2\ge 6$ and $m=3$.
\end{proof}

\begin{remark}[Rank and VC dimension]\label{rem:rank}
In any finite loopless oriented matroid the subsets shattered by the tope set
are precisely the independent sets of its underlying
matroid~\cite{bjorner1999}: an independent restriction is free, so every sign
pattern lifts to a tope, whereas a dependent subset contains a signed circuit
whose sign pattern is excluded by circuit--covector orthogonality (not
formalized in Lean here). Hence VC dimension coincides with oriented-matroid
rank whenever a finite loopless oriented matroid exists. For example, for
$m=2$ and $n\ge 4$, $W(n,2)$ is the sweep-order set of a configuration
spanning $\mathbb{R}^{n-2}$ (Theorem~\ref{thm:realizable}(b)), whose sweep
oriented matroid has rank $n-2$ in~\cite[Definition~3.2]{padrol2024},
matching Theorem~\ref{thm:vc}; similarly $W(n,1)$ spans $\mathbb{R}^{n-1}$ and
has VC dimension $n-1$ (Proposition~\ref{prop:vcm1}).
\end{remark}

\section{Computational Verification and Empirical Picture}\label{sec:comp}

Every number in this section is recomputed from the definitions by
\texttt{recompute.py} in exact integer arithmetic, reading each computed
sentence from this source file. The cardinality formula of
Corollary~\ref{cor:count} was confirmed by enumeration for every $n$ from $4$
to $8$ and every admissible~$m$.

\paragraph{The contraction chain and Knauer--Marc minors.}
In the proof of Theorem~\ref{thm:notom}, at $(n,m)=(6,3)$ the star restriction
has $20=\tbinom{5}{2}+\tbinom{5}{3}$ vectors and the terminal contraction has
$6=\tbinom{4}{2}$. At $(n,m)=(7,3)$ the star restriction has
$50=\tbinom{6}{2}+\tbinom{6}{3}+\tbinom{6}{4}$ vectors and the terminal
contraction has $6=\tbinom{4}{2}$, with $2$ contractions passing through $20$
vectors. As the Python box checks at $(6,3)$, the $6$ terminal vectors pairwise
differ in $2$ or $4$ coordinates. For Theorem~\ref{thm:kmminor}, at
$(n,m)=(6,3)$ the single halfspace restriction fixing $(1,6)$ to~$-$ produces
$Q_4^{--}(4)$ with $10$ vertices on $4$ coordinates, and at $(n,m)=(7,3)$ the
same single halfspace restriction produces $Q_5^{--}(5)$ with $25$ vertices on
$5$ coordinates.

\paragraph{Shattered sets and sweeps.}
For Theorems~\ref{thm:shattered} and~\ref{thm:vc}, at $n=6$ there are $1{,}365$
four-element subsets of $E_6$ and $3{,}003$ five-element subsets: $W(6,2)$
shatters all $1{,}080$ two-component spanning forests
($125+80+90+160+625=1{,}080$ by component size $c=1,\dots,5$), whereas $W(6,3)$
shatters exactly $455$ four-element sets ($125+80+90+160=455$, cutting off the
$625$ forests with $c=5$) and $0$ five-element sets. At $n=7$, the Cayley sum
of Remark~\ref{rem:cayley} gives $13{,}377$ two-component spanning forests in
total ($1{,}296+750+720+960+1{,}875+7{,}776=13{,}377$), of which $W(7,3)$
shatters exactly $5{,}601$ five-element sets (all $c\le 5$), verified by direct
enumeration over all $20{,}349$ five-element subsets of $E_7$. For
Theorem~\ref{thm:notmatroid} at $(6,3)$, the star $A$ of size $3$ and tree $B$
of size $4$ are both shattered, while all $4$ single-edge extensions
$A\cup\{e\}$ ($e\in B$) are not shattered. Table~\ref{tab:sweeps} reports words,
VC dimension, sweeps, and potential sweeps at $n=6$; the script also checks
every sweep count by literal composition and verifies
Theorem~\ref{thm:isometric}(a) by breadth-first search from every word.

\begin{table}[!h]
\centering
\caption{Window sets at $n=6$: words, VC dimension, sweeps, potential sweeps,
and potential sweeps that are not sweeps.}
\label{tab:sweeps}
\small
\begin{tabular}{lrrrrr}
\toprule
 & words & VC & sweeps & potential & gap \\
\midrule
$W(6,1)$ & $720$ & $5$ & $4{,}683$ & $4{,}683$ & $0$ \\
$W(6,2)$ & $480$ & $4$ & $2{,}521$ & $2{,}521$ & $0$ \\
$W(6,3)$ & $240$ & $4$ & $1{,}051$ & $1{,}071$ & $20$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent The realizable windows have gap~$0$, and all $20$ non-sweep
potential sweeps of $W(6,3)$ have block sizes $(1,4,1)$, matching
$I^{\mathrm{dS}}$.

\paragraph{Witnesses.}
For Theorem~\ref{thm:dasilva}, the word $\tau=126345\in W(6,3)$ gives
$I^{\mathrm{dS}}\circ\tau=163452$, with the letter~$6$ in position~$2$. For
Proposition~\ref{prop:tamura}, the full sign vectors to which none of the
circuits of $C_0$ conforms, reoriented at element~$3$, are exactly the $20$
vectors of the star restriction of $T_{W(6,3)}$. As a discriminating check on
the conformity direction, ${+}{+}{+}{+}{+}$ is excluded because the circuit
${+}{+}0{+}{+}$ conforms to it. For Theorem~\ref{thm:realizable}, for every $n$
from $4$ to $7$, every word of $W(n,1)$ and of $W(n,2)$ is the sweep order of
the constructed integer direction, with exact large-term cancellation; the
reverse inclusion is proved analytically.

\paragraph{Lean replay.}
The file \texttt{Verify.lean} lists $72$ declarations; the replayed
\texttt{axioms.out} has $74$ lines ($2$ multi-line wraps), and $0$ of them name
an axiom outside \texttt{propext}, \texttt{Quot.sound}, and
\texttt{Classical.\allowbreak{}choice}. The library (toolchain \texttt{v4.35.0})
uses no Mathlib or external dependency. Eight core theorems were graded \texttt{exact}
in a cross-family statement audit
(\texttt{Sweep\allowbreak{}Acycloid/\allowbreak{}audit.md}), and the eight theorems of
\texttt{Draft2\allowbreak{}Upgrades.lean} in a disjoint-model editorial review
(for Theorems~\ref{thm:main} and~\ref{thm:sweep} under the disclosed tope
reading of~\cite[Definition~7.13(i)]{padrol2024}). \texttt{Sanity.lean} holds
$17$ closed non-vacuity witnesses, $16$ of them for the $16$ numbered claims
(plus the superseded predecessor witness). Section~\ref{sec:trust-boundary}
is generated mechanically from the manifest and the Lean sources.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Sweep\allowbreak{}Acycloid} ($72$ audited declarations) using only standard axioms (\texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}, \texttt{propext}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\item \textbf{Main results:} $14$ of $14$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $14$ of $14$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $16$ of $16$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: automated check only.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($55$ definitions, $16$ theorem signatures), concrete sanity witnesses, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/sweep-acycloids-not-oriented-matroids}
\end{itemize}
\end{sloppypar}

{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.42\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.42\linewidth}@{}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:main}: Negative answer to Question~7.21 in every rank $r\ge 4$ & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim\_\allowbreak{}q721\_\allowbreak{}direct\_\allowbreak{}all\_\allowbreak{}ranks\_\allowbreak{}ge\_\allowbreak{}4} \\
Proposition~\ref{prop:count}: Reversal and bijection & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim1\_\allowbreak{}reversal\_\allowbreak{}and\_\allowbreak{}bijection} \\
Corollary~\ref{cor:count}: Window cardinality & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim\_\allowbreak{}window\_\allowbreak{}cardinality} \\
Theorem~\ref{thm:isometric}: Geodesic walks and single-pair edges & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim2\_\allowbreak{}isometric\_\allowbreak{}simple\_\allowbreak{}sweep\_\allowbreak{}acycloid} \\
Theorem~\ref{thm:sweep}: Simple allowable graph and simple sweep acycloid & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim\_\allowbreak{}simple\_\allowbreak{}allowable\_\allowbreak{}graph\_\allowbreak{}and\_\allowbreak{}sweep\_\allowbreak{}acycloid} \\
Theorem~\ref{thm:shattered}: Exact characterization of shattered sets & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim\_\allowbreak{}shattered\_\allowbreak{}characterization} \\
Theorem~\ref{thm:vc}: VC dimension for $m\ge 2$ & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim3\_\allowbreak{}vc\_\allowbreak{}dimension\_\allowbreak{}eq} \\
Proposition~\ref{prop:vcm1}: VC dimension for $m=1$ & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim\_\allowbreak{}vc\_\allowbreak{}m1} \\
Theorem~\ref{thm:notmatroid}: Failure of matroid augmentation on the shattered complex & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim\_\allowbreak{}shattered\_\allowbreak{}not\_\allowbreak{}matroid} \\
Lemma~\ref{lem:minors}: Restriction and repaired contraction & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim4\_\allowbreak{}restriction\_\allowbreak{}and\_\allowbreak{}repaired\_\allowbreak{}contraction} \\
Lemma~\ref{lem:fintope}: Finite-ground-set tope existence & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim\_\allowbreak{}exists\_\allowbreak{}tope\_\allowbreak{}fin} \\
Theorem~\ref{thm:notom}: Not an oriented matroid & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim5\_\allowbreak{}not\_\allowbreak{}oriented\_\allowbreak{}matroid} \\
Theorem~\ref{thm:dasilva}: A potential sweep that is not a sweep & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim6\_\allowbreak{}dasilva\_\allowbreak{}potential\_\allowbreak{}not\_\allowbreak{}sweep} \\
Theorem~\ref{thm:kmminor}: Explicit Knauer--Marc excluded partial-cube minor & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim\_\allowbreak{}knauer\_\allowbreak{}marc\_\allowbreak{}minor} \\
Proposition~\ref{prop:tamura}: Tamura's acycloid inside $W(6,3)$ & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim7\_\allowbreak{}tamura\_\allowbreak{}c0\_\allowbreak{}band63} \\
Theorem~\ref{thm:realizable}: Realizability for $m\le 2$ & Lean kernel & \texttt{Sweep\allowbreak{}Acycloid.\allowbreak{}claim8\_\allowbreak{}realizable\_\allowbreak{}m1\_\allowbreak{}m2} \\
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

\paragraph{The question and labelled poset strictness.}
Question~7.21 appears with identical wording in all three arXiv versions
of~\cite{padrol2024} (as Question~7.20 in v1 and~7.22 in v2) and as
Question~3.7.21 of Philippe's thesis~\cite[Section~3.7.4,
pp.~125--127]{philippe2024}. It sits in the chain of inclusions
of~\cite[Theorem~7.19]{padrol2024}: posets of sweeps of point configurations
are strictly contained in posets of sweeps of sweep oriented matroids, which
are contained in posets of sweeps of sweep acycloids. Viewed as posets of
labelled ordered partitions of $[n]$, the maximal (singleton-block) sweeps of
$W(r+2,3)$ recover $W(r+2,3)$; if this labelled poset were that of a sweep
oriented matroid, that oriented matroid would have tope set $T_{W(r+2,3)}$,
contradicting Theorem~\ref{thm:main}(d). So the second inclusion
of~\cite[Theorem~7.19]{padrol2024} is strict for posets of labelled ordered
partitions in every rank $r\ge 4$ (we make no claim up to abstract poset
isomorphism).

\paragraph{Handa, Tamura, and Knauer--Marc.}
By Proposition~7.4 of~\cite{handa1993} (p.~261), every non-matroidal
acycloid has at least five elements, so every sweep acycloid on $n\le 3$
letters ($|E_3|=3$) is an oriented matroid. His Proposition~7.7 (p.~262)
lists all four non-matroidal acycloids on five elements up to reorientation,
including Tamura's $C_0$, whose source is an unpublished private
communication (Reference~[48], p.~265: \emph{A.~Tamura, private
communication, 1985}). By Proposition~\ref{prop:tamura}, the star
restriction of $T_{W(6,3)}$ equals $C_0$ after reorienting coordinate~$3$,
while differing without reorientation (for instance,
$124635\in W(6,3)$ has star vector ${+}{+}{-}{+}{-}$, to which the fifth
original circuit conforms). Handa's Theorem~3.7 (p.~245, citing Fukuda and
Handa~\cite{fukuda1993}) characterizes tope graphs of rank-$\le 3$ oriented
matroids as antipodal planar partial cubes, framing the open rank-$3$ case.
Knauer and Marc~\cite{knauer2020} (Theorem~1.1, Section~5, p.~21, and
Corollary~7.2) show that a finite antipodal partial cube is the tope graph of
an oriented matroid if and only if it avoids $\mathcal{Q}^-$, and note
(Section~8, Problem~1, p.~32) that the four non-matroidal acycloids on five
elements arise from $Q_4^{--}(1),\dots,Q_4^{--}(4)$.
Theorem~\ref{thm:kmminor} exhibits $Q_{n-2m+4}^{--}(n-2m+4)$ inside
$T_{W(n,m)}$ for every $m\ge 3, 2m\le n$ by star restriction and $2m-5$
halfspace restrictions, whereas the contraction chain of
Theorem~\ref{thm:notom} ends at the constant-weight set $B(2m-2,m-1,m-1)$ on
$2m-2$ coordinates ($6$ vectors on $4$ coordinates at $(6,3)$). General
oriented-matroid theory is in~\cite{bjorner1999}.

\paragraph{Search record.}
Searches covered Google Scholar, arXiv, zbMATH, Semantic Scholar,
OEIS, MathOverflow, Mathematics Stack Exchange, GitHub, Zenodo, and HAL.
Semantic Scholar listed $13$ citing works of~\cite{padrol2024} ($2$ being
preprint and journal forms of the same paper); keyword searches across the
$12$ distinct preprint texts returned $0$ hits for ``Question~7.'' and
``sweep acycloid'', only bibliography hits for ``allowable graph'', and
passing mentions of ``sweep oriented'' and ``acycloid''. Those searches did
not read the citing texts in full and do not rule out an answer phrased in
different terminology. The primary full texts of~\cite{padrol2024},
\cite{philippe2024}, \cite{handa1993} (including scanned pages~261--263 and
265), and~\cite{knauer2020} (arXiv v3) were read in full. Not read or not
searched (noted as unread in the bibliography): the
monograph~\cite{bjorner1999}; the paywalled journal full texts
of~\cite{dasilva1995} and~\cite{fukuda1993} and the journal pagination of
\cite{knauer2020}; three open-access papers on antipodal partial cubes in
\emph{Discussiones Mathematicae Graph Theory} whose host could not be
verified; at least $7$ further citing works counted by Google Scholar ($20$
in all); OpenAlex and CORE; publisher web pages and Beaur's thesis; and
conference proceedings or Japanese-language reports on acycloids.

\paragraph{Open questions.}
\begin{enumerate}
\item Is every sweep acycloid of VC dimension~$3$ the tope set of an oriented
  matroid? By Handa~\cite[Theorem~3.7]{handa1993}, this asks whether every
  rank-$3$ sweep acycloid has a planar tope graph.
\item Is $W(6,3)$ the smallest non-matroidal sweep acycloid, by number of
  letters ($n=6$) or number of words ($240$)? Handa~\cite[Proposition~7.4]{handa1993}
  rules out $n\le 3$, leaving $n=4$ and $n=5$ open; we make no minimality claim.
\end{enumerate}

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

This draft directory contains the manuscript, \texttt{recompute.py} with
\texttt{recompute.out}, the independent Lean-source reader
\texttt{certificate.py} with \texttt{certificate.out}, the figure scripts
under \texttt{figures/}, the claim and reference ledgers, the trust-boundary
and fidelity manifests, and the pinned Lean~4 library under \texttt{lean/}.
\texttt{certificate.py} shares no code with \texttt{recompute.py}: it parses
the explicit data of the Lean library directly from the \texttt{.lean} sources
(Tamura's circuit table, the da~Silva block function, the two-element
counterexample of Lemma~\ref{lem:minors}(c), the closed sanity equalities of
\texttt{Examples.lean}, and the declaration lists of \texttt{Verify.lean} and
\texttt{axioms.out}), re-evaluates them with its own code, and checks that
every claim of the trust-boundary manifest names a declaration whose recorded
axioms are standard. Upstream SAT, DRAT, and C search files from the initial
$n=6$ exploration are not included in this bundle and are not needed to verify
any claim in this paper. Independent replay commands are
\texttt{python3 recompute.py} (uncached full brute-force mode), \texttt{python3 certificate.py},
and \texttt{lake build} followed by \texttt{lake env lean SweepAcycloid/\allowbreak{}Verify.lean}
inside \texttt{lean/}. All public release files, Lean~4 sources, and
verification records are available at
\url{https://github.com/mathdiscoveries/sweep-acycloids-not-oriented-matroids}
and on the companion result page
\url{https://mathdiscoveries.org/results/sweep-acycloids-not-oriented-matroids}.

AI research systems discovered the
family, developed and verified the proofs, constructed and audited the Lean~4
library, conducted the literature searches, and authored this manuscript. No
human mathematician has yet refereed the proof.

\appendix
\section{Proofs of Supporting Lemmas and Companion Results}\label{app:proofs}

This appendix collects the proofs deferred from Section~\ref{sec:proofs};
each result is also proved in the Lean~4 library (Section~\ref{sec:trust-boundary}).

\begin{proof}[Proof of Corollary~\ref{cor:count}]
Induct on $k$ using Proposition~\ref{prop:count}(b) at $m=1$ (where
$W(k+1,1)=S_{k+1}$) together with the row-major bijection
$\mathrm{Fin}(a)\times\mathrm{Fin}(b)\leftrightarrow\mathrm{Fin}(ab)$ to
construct an explicit bijection $S_k\leftrightarrow\mathrm{Fin}(k!)$. Compose
with Proposition~\ref{prop:count}(b); uniqueness of $c$ follows from the
pigeonhole principle on finite types.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:minors}]
(a) The axioms (V0)--(V3) survive precomposition. Fixing a tope $T_0$ of $\mathcal{L}$,
for any $X\in\mathcal{L}$ the vector $X\circ T_0\in\mathcal{L}$ has full
support, is therefore a tope, and satisfies $X\preceq X\circ T_0$; thus the
maximal elements of $\mathcal{L}|_\iota$ are precisely its full-support
vectors, which are the restrictions of topes.
(b) Coordinate~$e$ remains~$0$ under negation, composition, and elimination,
so $\mathcal{L}/e$ satisfies (V0)--(V3). If $(Y,+)$ and $(Y,-)$ are topes,
elimination at~$e$ yields $(Y,0)\in\mathcal{L}$, so $Y\in\mathcal{L}/e$ has
full support and is a tope. Conversely, if $Y$ is a tope of $\mathcal{L}/e$,
since $Y_0\in\mathcal{L}/e$ has full support, $Y\preceq Y\circ Y_0$ forces
$Y=Y\circ Y_0$ (full support); with $X=(Y,0)\in\mathcal{L}$, both
$X\circ(Y_0,\pm)=(Y,\pm)$ lie in $\mathcal{L}$ and have full support, so both
are topes.
(c) Direct check: contracting the second coordinate yields $\{0\}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fintope}]
Every covector $X\in\mathcal{L}$ has support size at most $k$, and
$0\in\mathcal{L}$ by~(V0). Choose $T\in\mathcal{L}$ maximizing the support
size. If $U\in\mathcal{L}$ satisfies $T\preceq U$ and $U_i\neq T_i$ for some
$i$, then $T_i=0$ and $U_i\neq 0$, giving strictly larger support size than
$T$, a contradiction. Hence $U=T$ and $T$ is a tope.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kmminor}]
Since $2m\le n$, $N=n-2m+4\ge 4$ and $k_++k_-+N=n-1$. By the star-restriction
characterization proved inside Theorem~\ref{thm:notom}, a full sign vector
$Y\in\{+,-\}^{n-1}$ occurs as $(X^\sigma_{(i,n)})_{1\le i\le n-1}$ for some
$\sigma\in W(n,m)$ if and only if $m-1\le \#\{i:Y_i=+\}\le n-m$. Fixing the
first $k_+=m-3$ coordinates of $Y$ to~$+$ and the next $k_-=m-2$ coordinates
to~$-$ leaves the remaining $N$ coordinates $v$ contributing
$\#\{i:Y_i=+\}=k_++\#\{i:v_i=+\}$. The inequalities
$m-1\le (m-3)+\#\{i:v_i=+\}\le n-m$ simplify identically to
$2\le \#\{i:v_i=+\}\le n-2m+3=N-1$, which defines $Q_N^{--}(N)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tamura}]
Equivalence of (i) and (ii) holds because the letters before~$6$ in
$\sigma\in W(6,3)$ can be any $2$- or $3$-element subset of $[5]$. Negating
coordinate~$3$ turns the five circuits of $C_0$ into the five vectors with one
$0$ and four~$+$; none of these five vectors or their negatives conforms to a
full vector $v\in\{+,-\}^5$ if and only if $v$ has at most three of each sign,
that is, two or three plus signs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:realizable}]
(a) Set $P(1)=0$ and $P(k+1)=e_k$ for $1\le k\le n-1$. For $\sigma\in S_n$, the
direction $u_k=\sigma^{-1}(k+1)-\sigma^{-1}(1)$ yields
$\langle u,P(i)\rangle=\sigma^{-1}(i)-\sigma^{-1}(1)$.
(b) Set $P(1)=0$, $P(k+1)=(n-1)e_k$ for $1\le k\le n-2$, and
$P(n)=(1,\dots,1)\in R^{n-2}$, so $(n-1)\langle u,P(n)\rangle=
\sum_{i=1}^{n-1}\langle u,P(i)\rangle$ for every $u\in R^{n-2}$. Thus
$\langle u,P(n)\rangle$ can never be the strict minimum or strict maximum, so
every sweep order lies in $W(n,2)$. Conversely, given $\sigma\in W(n,2)$ with
$p=\sigma^{-1}(n)$ and $q=n-p$ (so $p-1\ge 1$ and $q\ge 1$), set $M=n^2$ and
for each $i<n$ at position $s=\sigma^{-1}(i)$ set $v_i=-Mq+s$ if $s<p$ and
$v_i=M(p-1)+s$ if $s>p$. The large terms cancel identically:
$(p-1)(-Mq)+qM(p-1)=0$, leaving $0<\sum_{i=1}^{n-1}v_i\le (n-1)n<M$. With
$u_k=v_{k+1}-v_1$ ($1\le k\le n-2$), we have
$\langle u,P(i)\rangle=(n-1)v_i-(n-1)v_1$ for $i<n$ and
$\langle u,P(n)\rangle=\sum_{j=1}^{n-1}v_j-(n-1)v_1$. Comparing
$\sum_{j=1}^{n-1}v_j$ directly with $(n-1)v_i$ avoids division in $R$: for
$s<p$ we have $v_i\le -M+n-1<0$ so $(n-1)v_i<0<\sum_j v_j$, whereas for $s>p$
we have $v_i\ge M+1>M$ so $(n-1)v_i>M>\sum_j v_j$, and within each group
$(n-1)v_i$ increases strictly with $s$. Thus $u$ sweeps $P$ in order~$\sigma$.
\end{proof}

\end{document}